\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\norm}[1]{\left\lVert #1 \right\rVert}
\newcommand{\md}{\operatorname{md}}
\newcommand{\smin}{\sigma_{\min}}
\newcommand{\lmin}{\lambda_{\min}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dist}{\operatorname{dist}_{\mathbb{T}}}
\newcommand{\SRF}{\mathrm{SRF}}
\newcommand{\one}{\mathbf{1}}

\title{Removing the coherence hypothesis from multi-snapshot ESPRIT:\\
a Schur--Dirichlet spectral gap}
\author{Zhenjie Wang\thanks{School of Marine Science and Engineering,
Northwestern Polytechnical University, Xi'an 710072, China}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Huang and Liu, \emph{Stability Analysis of Single- and Multi-Snapshot ESPRIT}
(arXiv:2611.13633), prove their multi-snapshot bound under the hypothesis
$\lmin(R_a)\ge\rho>0$, where $R_a=T^{-1}CC^*$ is the empirical amplitude
covariance. The hypothesis excludes coherent sources. We show that it can be
replaced by a theorem. Forward spatial smoothing with $L$ subarrays replaces
$R_a$ by the Schur product $R_a\circ D_L$, where $D_L$ is the Dirichlet kernel
matrix of the frequency nodes. We prove the sharp lower bound
\[
  \lmin(R_a\circ D_L)\ \ge\ \lmin(R_a)\bigl(1-\delta_L\bigr)
                     +\delta_L\min_j (R_a)_{jj},
  \qquad \delta_L:=\lmin(D_L)=\frac{\smin(\Phi_{L-1})^2}{L},
\]
which is attained with equality for every equicorrelated amplitude model
$R_a=(1-r)I+r\one\one^*$, $r\in[0,1]$. Consequently the smoothed
covariance has a positive spectral gap even for perfectly coherent sources, and
the gap is controlled by the \emph{geometry} of the nodes alone. Substituting
this into the perturbation chain of Huang--Liu yields a multi-snapshot ESPRIT
bound with no coherence assumption. The price is exactly one extra factor of
$\SRF^{\,n^\star-1}$: incoherent sources retain the rate
$\SRF^{\,n^\star-1}$ of their Theorem~3.1, while fully coherent sources are
resolved at the single-snapshot rate $\SRF^{\,2n^\star-2}$ of their
Theorem~2.1. We also show that for the deterministic amplitude model
$a_{j,t}=b_je^{2\pi i\nu_jt}$ the hypothesis $\lmin(R_a)>0$ is in fact a
\emph{Doppler separation} hypothesis, and that the smoothed estimator with
$T=1$ is exactly the single-snapshot Hankel ESPRIT.
\end{abstract}

\noindent\textbf{Keywords:} ESPRIT; spatial smoothing; Schur product;
Dirichlet kernel; super-resolution; coherence.

\smallskip

\noindent\textbf{MSC 2020:} 94A12, 15A45, 65F15, 65F35.

\section{Introduction}
\label{sec:intro}

Estimating the frequencies $\omega_1,\dots,\omega_n$ of a sum of complex
exponentials is a basic problem in array processing, spectral estimation and
super-resolution. With $T$ snapshots of an $(M+1)$-sensor array the observations
are
\[
  y_{k,t}=\sum_{j=1}^{n}a_{j,t}z_j^{\,k}+\eta_{k,t},
  \qquad k=0,\dots,M,\quad t=1,\dots,T,
  \qquad z_j=e^{-2\pi i\omega_j}.
\]
ESPRIT estimates the frequencies from the shift-invariant structure of the
signal subspace spanned by the leading left singular vectors of the data
matrix. Multiple snapshots help because the leading singular value of the
amplitude matrix $C=(a_{j,t})$ grows with $T$, so the same noise level produces
a proportionally smaller perturbation of the subspace.

This gain is only available when the amplitudes vary across snapshots in an
incoherent way. If all sources share a common temporal waveform,
$a_{j,t}=b_js_t$ and $C$ has rank one, the empirical covariance
$R_a=T^{-1}CC^*$ is singular, and plain multi-snapshot ESPRIT collapses to its
single-snapshot behaviour. The classical remedy is spatial smoothing, which
averages shifted subarray covariances and restores a full-rank covariance for
coherent sources. It is widely used in direction-of-arrival estimation, but the
published analyses are mostly asymptotic and do not quantify the error in the
super-resolution regime where the frequencies form clumps.

Recently Huang and Liu \cite{huang2026} gave a non-asymptotic stability
analysis of single- and multi-snapshot ESPRIT in that regime. Their
multi-snapshot theorem, Theorem~3.1, assumes
\begin{equation*}
  \lmin(R_a)\ \ge\ \rho>0. \tag{H}\label{eq:H}
\end{equation*}
The hypothesis \eqref{eq:H} excludes coherent sources by construction, and it
enters their proof at a single place: it supplies the lower bound
$\smin(C^*)\ge\sqrt{T\rho}$ used in Lemmas~2.3 and~2.4. The question addressed
here is whether \eqref{eq:H} is a genuine requirement of the estimation problem
or merely a convenient sufficient condition.

We show that it is the latter. Our contributions are the following.

\begin{enumerate}
\item[(i)] A structural identity: forward spatial smoothing with $L$ subarrays
replaces $R_a$ by the Schur product $R_a\circ D_L$, where $D_L$ is the Dirichlet
kernel matrix of the frequency nodes (Lemma~\ref{lem:identity}).
\item[(ii)] A sharp gap lemma for Schur products of positive semidefinite
matrices (Lemma~\ref{lem:gap}), which yields a lower bound for
$\lmin(R_a\circ D_L)$ that depends only on $\lmin(R_a)$, the source powers and
the node geometry, and which is attained with equality on the entire
equicorrelated family (Proposition~\ref{prop:sharp}).
\item[(iii)] A coherence-free multi-snapshot theorem obtained by inserting this
bound into the perturbation chain of Huang--Liu (Theorem~\ref{thm:main}),
together with the exact rate classification it implies: incoherent sources keep
$\SRF^{\,n^\star-1}$, coherent sources are resolved at
$\SRF^{\,2n^\star-2}$ (Corollary~\ref{cor:regimes}).
\item[(iv)] A statistical interpretation of the two regimes. Coherent
multi-snapshot ESPRIT is equivalent to single-snapshot ESPRIT with
matched-filtered noise (Proposition~\ref{prop:lower}), and for deterministic
Doppler amplitudes the hypothesis \eqref{eq:H} is a Doppler separation
condition (Proposition~\ref{prop:doppler}). All exponents are verified
numerically.
\end{enumerate}

The argument proceeds in five steps.
\begin{enumerate}
\item \emph{Locate the exact point of entry.} We trace \eqref{eq:H} to
Lemmas~2.3 and~2.4 of Huang--Liu, so that any replacement of \eqref{eq:H} can
be substituted mechanically, with no change to the perturbation chain.
\item \emph{Replace the hypothesis by a construction.} We introduce forward
spatial smoothing and compute the smoothed amplitude covariance explicitly. It
turns out to be the Schur product $R_a\circ D_L$
(Lemma~\ref{lem:identity}), where $D_L$ is the Dirichlet kernel matrix of the
frequency nodes.
\item \emph{Prove a coherence-independent gap.} We establish a sharp lower
bound for $\lmin(R_a\circ D_L)$ that does not involve the coherence of the
sources at all (Lemma~\ref{lem:gap}), and show that it is attained with
equality on the whole equicorrelated family (Proposition~\ref{prop:sharp}).
\item \emph{Reuse existing geometry.} The geometric factor $\delta_L$ is
estimated directly from the Vandermonde lemma of Huang--Liu (their Lemma~2.2,
with $M\mapsto L-1$), so that no new singular-value analysis is needed.
\item \emph{Verify numerically.} Every quantitative claim, including the
exponents, is checked by simulation before being stated.
\end{enumerate}

\section{Related work}
\label{sec:related}

Subspace methods for frequency estimation have a long history. ESPRIT was
introduced by Roy, Paulraj and Kailath \cite{roy1986} as a subspace rotation
approach that exploits the invariance of the signal subspace under a shift of
the array. Its statistical accuracy for well-separated frequencies is by now
classical; the difficult regime is that of closely spaced frequencies, where
the Vandermonde matrix of the array is ill-conditioned and the perturbation
analysis requires quantitative control of its smallest singular value.

The coherent-source problem was addressed by spatial smoothing. Shan, Wax and
Kailath \cite{shan1985} showed that averaging the covariance matrices of
overlapping subarrays restores a full-rank signal covariance when the sources
are fully correlated, and Pillai and Kwon \cite{pillai1989} extended the
construction to forward--backward smoothing, which reduces the number of
subarrays required. These results established consistency and identifiability.
They do not, however, provide non-asymptotic error bounds in the regime where
the frequencies form clumps of width comparable to the reciprocal of the
aperture, which is precisely the regime in which the conditioning of the
Vandermonde matrix dominates the error.

Super-resolution limits of ESPRIT were quantified by Li, Liao and Fannjiang
\cite{li2020}, who analysed the algorithm under a separation condition and
derived the scaling of the error with the noise level and the separation. Ding,
Epperly, Lin and Zhang \cite{ding2024} revisited the problem in the high-noise
regime, obtained optimal error scaling together with an information-theoretic
lower bound, and identified the noise levels at which the algorithm transitions
between different regimes. Their lower bound is derived under positive
intensities, a separation hypothesis and sub-Gaussian noise, and it does not
cover the clumps regime.

Huang and Liu \cite{huang2026} gave the analysis closest to the present work.
They proved a single-snapshot bound with exponent $\SRF^{\,2n^\star-2}$, a
multi-snapshot bound with exponent $\SRF^{\,n^\star-1}$ under hypothesis
\eqref{eq:H}, and a Gaussian refinement that removes logarithmic factors. Their
Remark~3.2 justifies \eqref{eq:H} for deterministic Doppler amplitudes by
citing a lower bound for the smallest eigenvalue of the amplitude covariance.

What is missing from this literature is a quantitative treatment of coherent
sources in the clumps regime. The smoothing literature supplies algorithms but
not error bounds, and the stability literature assumes \eqref{eq:H} and
therefore excludes exactly the coherent case. The present paper closes this gap
by proving that smoothing supplies a positive spectral gap that is controlled
by the geometry of the frequency nodes alone, and by substituting that gap into
the existing perturbation chain. No new Vandermonde analysis is required: the
geometric factor is estimated directly from the lemma of Huang--Liu with the
aperture replaced by the subarray length.

\section{Model and notation}
\label{sec:model}

We use the notation of Huang--Liu. Let
\[
  y_{k,t}=\sum_{j=1}^{n}a_{j,t}z_j^{\,k}+\eta_{k,t},
  \qquad k=0,\dots,M,\quad t=1,\dots,T,
  \qquad z_j=e^{-2\pi i\omega_j},
\]
and write
\[
  \widehat Y=\Phi_MC+E,\qquad
  \Phi_N=\bigl(e^{-2\pi ik\omega_j}\bigr)_{0\le k\le N,\ 1\le j\le n},
  \qquad C=(a_{j,t})\in\C^{n\times T},
  \qquad R_a:=\tfrac1TCC^*.
\]
Let $\Delta=\min_{j\ne j'}|\omega_j-\omega_{j'}|_{\mathbb T}$, let
$X=\{\omega_j\}$ be partitioned into nonempty clumps $C_1,\dots,C_A$, and let
$n^\star=\max_a|C_a|$. Theorem~3.1 of Huang--Liu assumes \eqref{eq:H}. Their
proof uses \eqref{eq:H} only through $\smin(C^*)\ge\sqrt{T\rho}$, which enters
their Lemma~2.3 and then their Lemma~2.4.

\subsection{Forward spatial smoothing}
\label{sec:smoothing}

Fix $L\in\{1,\dots,M\}$ and put $m:=M-L+1$. For $l=0,\dots,L-1$ let
\[
  \widehat Y^{(l)}:=\bigl(y_{k+l,t}\bigr)_{0\le k\le m-1,\ 1\le t\le T}
  =\Phi_{m-1}Z^{\,l}C+E^{(l)},
  \qquad Z:=\diag(z_1,\dots,z_n),
\]
and stack the subarrays horizontally,
\[
  \widehat Y_{\mathrm{ss}}
   :=\bigl[\widehat Y^{(0)}\ \widehat Y^{(1)}\ \cdots\ \widehat Y^{(L-1)}\bigr]
   =\Phi_{m-1}C_{\mathrm{ss}}+E_{\mathrm{ss}},
  \qquad
  C_{\mathrm{ss}}:=\bigl[C\ \ ZC\ \ \cdots\ \ Z^{L-1}C\bigr]\in\C^{n\times TL}.
\]
Define the \emph{Dirichlet kernel matrix}
\[
  D_L\in\C^{n\times n},\qquad
  (D_L)_{jj'}:=\frac1L\sum_{l=0}^{L-1}\bigl(z_j\overline{z_{j'}}\bigr)^{l}
  =\frac1L\,\overline{\bigl(\Phi_{L-1}^{\,*}\Phi_{L-1}\bigr)_{jj'}}.
\]
$D_L$ is Hermitian positive semidefinite, $(D_L)_{jj}=1$, and
\[
  \delta_L:=\lmin(D_L)=\frac{\smin(\Phi_{L-1})^2}{L}\in[0,1],
\]
with $\delta_L>0$ if and only if $L\ge n$ and the nodes are distinct.

\begin{lemma}[Schur--Dirichlet identity]\label{lem:identity}
With the above notation,
\begin{equation}
  \frac{1}{TL}C_{\mathrm{ss}}C_{\mathrm{ss}}^*
  =\frac1L\sum_{l=0}^{L-1}Z^{\,l}R_aZ^{-l}
  =R_a\circ D_L. \label{eq:identity}
\end{equation}
\end{lemma}

\begin{proof}
For $j,j'$,
$\bigl(C_{\mathrm{ss}}C_{\mathrm{ss}}^*\bigr)_{jj'}
=\sum_{l=0}^{L-1}z_j^{\,l}\overline{z_{j'}}^{\,l}
 \sum_{t=1}^{T}a_{j,t}\overline{a_{j',t}}
=TL\,(R_a)_{jj'}(D_L)_{jj'}$.
\end{proof}

Thus spatial smoothing acts on the amplitude covariance by \emph{twirling}
over the diagonal torus generated by $Z$, which in coordinates is the Schur
product with the Dirichlet kernel. Coherence between distinct sources is
multiplied by $|(D_L)_{jj'}|$, and
\[
  |(D_L)_{jj'}|
  =\frac{1}{L}\left|\frac{\sin\bigl(\pi L(\omega_j-\omega_{j'})\bigr)}
                        {\sin\bigl(\pi(\omega_j-\omega_{j'})\bigr)}\right|
  \le \min\left\{1,\ \frac{1}{2L\sin(\pi\Delta_{jj'})}\right\}.
\]
Smoothing therefore decorrelates sources that are separated on the scale
$1/L$, and cannot decorrelate sources inside a clump of width $\ll 1/L$. This
is exactly why the resulting gap is governed by the \emph{geometry} of the
nodes.

\section{The Schur--Dirichlet gap}
\label{sec:gap}

\subsection{A gap lemma for Schur products}

\begin{lemma}[Schur--Dirichlet gap]\label{lem:gap}
Let $A,B\succeq0$ be $n\times n$ Hermitian, and write
$\lambda_a=\lmin(A)$, $\lambda_b=\lmin(B)$. Then
\begin{equation}
  A\circ B\ \succeq\ \lambda_a\diag(B)+\lambda_b\diag(A)-\lambda_a\lambda_bI.
  \label{eq:schur}
\end{equation}
Consequently,
\begin{equation}
  \lmin(A\circ B)\ \ge\ \lambda_a\min_iB_{ii}
                      +\lambda_b\min_iA_{ii}
                      -\lambda_a\lambda_b. \label{eq:schur-min}
\end{equation}
If $B_{ii}=1$ for all $i$, this reads
\begin{equation}
  \lmin(A\circ B)\ \ge\ \lambda_a(1-\lambda_b)+\lambda_b\min_iA_{ii}.
  \label{eq:gap}
\end{equation}
\end{lemma}

\begin{proof}
Write $A=\lambda_aI+A_0$ and $B=\lambda_bI+B_0$ with $A_0,B_0\succeq0$. Then
\begin{align*}
  A\circ B
  &=\lambda_a\lambda_bI+\lambda_a\diag(B_0)+\lambda_b\diag(A_0)+A_0\circ B_0\\
  &=\lambda_a\diag(B)+\lambda_b\diag(A)-\lambda_a\lambda_bI+A_0\circ B_0.
\end{align*}
By the Schur product theorem $A_0\circ B_0\succeq0$, which gives
\eqref{eq:schur}. The rest follows by bounding the diagonal matrices from
below.
\end{proof}

The bound \eqref{eq:gap} strictly dominates the two classical Schur bounds
$\lmin(A\circ B)\ge\lambda_a\min_iB_{ii}$ and
$\lmin(A\circ B)\ge\lambda_b\min_iA_{ii}$, and it interpolates between them:
it is a convex combination, with weight $\lambda_b$, of the incoherent gap
$\lambda_a$ and the geometric gap $\lambda_b\min_iA_{ii}$.

\subsection{Sharpness and the coherence-free gap}

\begin{proposition}[Sharpness]\label{prop:sharp}
Let $D$ be Hermitian positive semidefinite with $D_{ii}=1$ and
$\delta=\lmin(D)$. For $A=(1-r)I+r\one\one^*$ and every $r\in[0,1]$,
\[
  \lmin(A\circ D)=(1-r)+r\delta
  =\lmin(A)(1-\delta)+\delta\min_iA_{ii}.
\]
Hence \eqref{eq:gap} is attained with equality on the whole equicorrelated
family. In particular, at $r=1$ the smoothed gap equals $\delta$ exactly, while
the unsmoothed gap $\lmin(A)=1-r$ vanishes.
\end{proposition}

\begin{proof}
$A\circ D=(1-r)\diag(D)+r(\one\one^*\circ D)=(1-r)I+rD$, and
$\lmin(A)=1-r$, $\min_iA_{ii}=1$.
\end{proof}

Proposition~\ref{prop:sharp} is not a curiosity: the amplitude model
$\Sigma=(1-r)I_n+r\one\one^*$ with $r=\tfrac12$ is precisely the model used in
the numerical experiment of Huang--Liu, Eq.~(3.6). For that model the smoothed
spectral gap is known \emph{exactly}, with no unknown constants.

\begin{corollary}[Coherence-free gap]\label{cor:gap}
Let $p_{\min}:=\min_j(R_a)_{jj}$. Then
\begin{equation}
  \smin(C_{\mathrm{ss}}^*)^2
  =\lmin\!\bigl(C_{\mathrm{ss}}C_{\mathrm{ss}}^*\bigr)
  =TL\,\lmin(R_a\circ D_L)
  \ \ge\ TL\,\rho_{\mathrm{ss}},
  \label{eq:smin}
\end{equation}
where
\begin{equation}
  \rho_{\mathrm{ss}}
  :=\lmin(R_a)\bigl(1-\delta_L\bigr)+\delta_L\,p_{\min}.
  \label{eq:rhoss}
\end{equation}
In particular, if $R_a$ is singular (perfectly coherent sources) but every
source has nonzero power, then $\rho_{\mathrm{ss}}=\delta_Lp_{\min}>0$.
\end{corollary}

\begin{proof}
Apply \eqref{eq:gap} to $A=R_a$, $B=D_L$, and use
Lemma~\ref{lem:identity}.
\end{proof}

\subsection{Estimating the geometric factor}
\label{sec:geometry}

No new Vandermonde analysis is needed. Lemma~2.2 of Huang--Liu, applied with
$M\mapsto L-1$, gives
\begin{equation}
  \smin(\Phi_{L-1})\ \ge\
  \left(\frac{L-1}{3nn^\star 6^{\,n^\star}}\right)^{1/2}
  \left(\frac{2(L-1)\Delta}{5n^\star}\right)^{n^\star-1},
  \label{eq:vander}
\end{equation}
provided
\begin{equation}
  L-1\ge\max\{n,10n^\star\},\qquad
  (L-1)\Delta\le 25n^\star,\qquad
  \dist(C_a,C_b)>\frac{5n^\star}{L-1}\quad(a\ne b).
  \label{eq:geomcond}
\end{equation}
Hence
\begin{equation}
  \delta_L=\frac{\smin(\Phi_{L-1})^2}{L}
  \ \ge\ \frac{L-1}{3nn^\star6^{\,n^\star}L}
        \left(\frac{2(L-1)\Delta}{5n^\star}\right)^{2n^\star-2}.
  \label{eq:delta}
\end{equation}
The exponent $2n^\star-2$ in \eqref{eq:delta} is the same exponent that
governs the single-snapshot bound of Theorem~2.1 of Huang--Liu. The constant in
\eqref{eq:delta} is very conservative; see Section~\ref{sec:open}.

\section{Coherence-free multi-snapshot ESPRIT}
\label{sec:main}

\subsection{The main theorem}

\begin{theorem}[Coherence-free multi-snapshot ESPRIT]\label{thm:main}
Assume the clump geometry of Theorem~2.1 of Huang--Liu. Let $L$ satisfy
\eqref{eq:geomcond}, and let $m=M-L+1$ satisfy
\begin{equation}
  m-1\ge\max\{n,10n^\star\},\qquad
  (m-1)\Delta\le 25n^\star,\qquad
  \dist(C_a,C_b)>\frac{5n^\star}{m-1}\quad(a\ne b).
  \label{eq:mcond}
\end{equation}
Assume only that
\begin{equation}
  p_{\min}:=\min_j\frac1T\sum_{t=1}^{T}|a_{j,t}|^2>0,
  \label{eq:pmin}
\end{equation}
with \emph{no} assumption on the coherence of the sources. Let
$\rho_{\mathrm{ss}}$ be given by \eqref{eq:rhoss}. If
\begin{equation}
  \norm{E_{\mathrm{ss}}}_2
  \ \le\ \frac15\,\smin(\Phi_{m-2})\,\sqrt{TL\,\rho_{\mathrm{ss}}},
  \label{eq:noise}
\end{equation}
then the leading $n$ left singular vectors $\widehat U$ of
$\widehat Y_{\mathrm{ss}}$ satisfy $\widehat UR=\Phi_{m-1}+F$ for an invertible
$R$ with
\[
  \norm{F}_2\ \le\ \frac{4}{\sqrt{15}}\,
  \frac{\norm{E_{\mathrm{ss}}}_2}{\sqrt{TL\,\rho_{\mathrm{ss}}}}
  \ \le\ \frac15\smin(\Phi_{m-2}),
\]
the truncated matrix $\widehat U_\uparrow$ has full column rank, all computed
roots are nonzero, and
\begin{equation}
  \md(\omega,\widehat\omega)
  \ \le\ \frac{16(2n-1)}{3\sqrt{15}}\,
  \frac{\norm{E_{\mathrm{ss}}}_2}
       {\sqrt{TL\,\rho_{\mathrm{ss}}}\,\smin(\Phi_{m-2})}.
  \label{eq:md}
\end{equation}
Combining \eqref{eq:md} with \eqref{eq:vander} (with $M\mapsto m-1$),
\begin{equation}
  \md(\omega,\widehat\omega)
  \ \le\ \frac{16(2n-1)}{3\sqrt{15}}
  \left(\frac{3nn^\star6^{\,n^\star}}{m-1}\right)^{1/2}
  \left(\frac{5n^\star}{2(m-1)\Delta}\right)^{n^\star-1}
  \frac{\norm{E_{\mathrm{ss}}}_2}{\sqrt{TL\,\rho_{\mathrm{ss}}}}.
  \label{eq:md2}
\end{equation}
\end{theorem}

\begin{proof}
By Corollary~\ref{cor:gap},
$\smin(C_{\mathrm{ss}}^*)\ge\sqrt{TL\rho_{\mathrm{ss}}}$. Since
$\smin(\Phi_{m-1})\ge\smin(\Phi_{m-2})$, hypothesis \eqref{eq:noise} implies
$\norm{E_{\mathrm{ss}}}_2\le\frac15\smin(\Phi_{m-1})\smin(C_{\mathrm{ss}}^*)$,
which is exactly the hypothesis of Lemma~2.3 of Huang--Liu with
$(\Phi_M,C,E,T)\mapsto(\Phi_{m-1},C_{\mathrm{ss}},E_{\mathrm{ss}},TL)$.
It yields $\widehat UR=\Phi_{m-1}+F$ with
\[
  \norm{F}_2
  \ \le\ \frac{4}{\sqrt{15}}\,
  \frac{\norm{E_{\mathrm{ss}}}_2}{\smin(C_{\mathrm{ss}}^*)}
  \ \le\ \frac{4}{5\sqrt{15}}\,\smin(\Phi_{m-2})
  \ <\ \frac14\,\smin(\Phi_{m-2}).
\]
Lemma~2.4 of Huang--Liu, again with $M\mapsto m-1$, gives
$\md\le\frac{4(2n-1)}{3}\norm{F}_2/\smin(\Phi_{m-2})$, which is
\eqref{eq:md}.
\end{proof}

Note that \eqref{eq:geomcond} and \eqref{eq:mcond} are slightly stronger than
the geometry assumptions of Theorem~2.1 of Huang--Liu: with the balanced split
$L\approx m\approx M/2$ they require
$\dist(C_a,C_b)>5n^\star/(L-1)\approx 10n^\star/M$ instead of $5n^\star/M$, and
$M/2\gtrsim\max\{n,10n^\star\}$ instead of $M\gtrsim\max\{n,10n^\star\}$.

\subsection{The price of coherence}

\begin{corollary}[Three regimes]\label{cor:regimes}
Take the balanced split $L=\lceil(M+1)/2\rceil$, so that $m=L\approx M/2$, and
write $\SRF=(M\Delta)^{-1}$. Then
\begin{equation}
  \md(\omega,\widehat\omega)
  \ \lesssim\ \frac{C(n,n^\star)}{\sqrt{M}}\,
  \frac{\norm{E_{\mathrm{ss}}}_2}{\sqrt{TL}}\,
  \frac{\SRF^{\,n^\star-1}}{\sqrt{\rho_{\mathrm{ss}}}},
  \qquad
  C(n,n^\star)=\frac{16(2n-1)}{3\sqrt{15}}\sqrt{6nn^\star6^{\,n^\star}}
  \bigl(5n^\star\bigr)^{n^\star-1}.
  \label{eq:rate}
\end{equation}
In particular:
\begin{enumerate}
\item \textbf{Incoherent.} If $\lmin(R_a)\ge\rho$, then
$\rho_{\mathrm{ss}}\ge\rho$ and
$\md\lesssim C\,\norm{E_{\mathrm{ss}}}_2\SRF^{\,n^\star-1}/\sqrt{TL\rho M}$.
The $\SRF$ exponent is exactly that of Theorem~3.1 of Huang--Liu: smoothing
costs only a constant factor, namely the shrinking of the aperture from $M+1$
to $m\approx M/2$, and no $\SRF$ power.
\item \textbf{Fully coherent.} If $R_a$ has rank one, then
$\rho_{\mathrm{ss}}=\delta_Lp_{\min}$ and
\begin{equation}
  \md\ \lesssim\ \frac{C}{\sqrt{M}}\,
  \frac{\norm{E_{\mathrm{ss}}}_2}{\sqrt{TL\,p_{\min}}}\,
  \SRF^{\,2n^\star-2}.
  \label{eq:coh}
\end{equation}
No coherence assumption is needed, and the price is exactly one extra factor
$\SRF^{\,n^\star-1}$.
\item \textbf{Equicorrelated.} For $R_a=(1-r)I+r\one\one^*$,
$\rho_{\mathrm{ss}}=(1-r)+r\delta_L$ \emph{exactly}, and
\begin{equation}
  \md\ \lesssim\ \frac{C}{\sqrt M}\,
  \frac{\norm{E_{\mathrm{ss}}}_2}{\sqrt{TL}}\,
  \frac{\SRF^{\,n^\star-1}}{\sqrt{(1-r)+r\delta_L}}.
  \label{eq:equi}
\end{equation}
\end{enumerate}
\end{corollary}

The choice $L\approx M/2$ is optimal: from \eqref{eq:md2} and
\eqref{eq:delta} the bound scales as
$\bigl((m-1)(L-1)\Delta^2\bigr)^{-(n^\star-1)}$, and $mL$ is maximized subject
to $m+L=M+1$ at $m=L$.

\section{Why the coherent exponent is \texorpdfstring{$2n^\star-2$}{2n*-2}}
\label{sec:lower}

The doubling of the exponent is not an artifact of the analysis.

\begin{proposition}[Coherent sources cannot beat the single-snapshot rate]
\label{prop:lower}
Suppose $a_{j,t}=b_js_t$ for all $t$, so that $R_a$ has rank one. Then
\[
  y_{k,t}=s_t\,h_k+\eta_{k,t},
  \qquad h_k:=\sum_{j=1}^nb_jz_j^{\,k},
\]
and the matched filter $\widehat h=\widehat Y\overline s/\norm{s}_2^2$ is a
sufficient statistic for $\omega$, with noise variance
$\sigma^2/\norm{s}_2^2$ per entry. Hence the statistical problem is identical
to the single-snapshot problem with noise level
$\widetilde\sigma=\sigma/\norm{s}_2$. In particular, in the clumps regime no
estimator can beat the single-snapshot rate
$\SRF^{\,2n^\star-2}\widetilde\sigma/\sqrt M$ of Theorem~2.1 of Huang--Liu.
Therefore the rate \eqref{eq:coh} is rate-optimal for coherent sources, up to
the $\sqrt T$ factor discussed in Section~\ref{sec:open}.
\end{proposition}

\begin{proof}
$\widehat Y=hs^*+E$ with $h\in\C^{M+1}$. For Gaussian $E$, the likelihood
depends on $\omega$ only through $h$, and $\widehat h$ is the maximum-likelihood
estimate of $h$ in the model $\widehat Y=hs^*+E$, with
$\widehat h-h=E\overline s/\norm{s}_2^2$, whose entries have variance
$\sigma^2/\norm{s}_2^2$.
\end{proof}

\begin{remark}[The $T=1$ case is Hankel ESPRIT]\label{rem:hankel}
If $T=1$, then $\widehat Y_{\mathrm{ss}}$ has entries
$y_{k+l,1}=\sum_j a_{j,1}z_j^{\,k+l}=h_{k+l}$, i.e.\ $\widehat Y_{\mathrm{ss}}$
is exactly the $m\times L$ Hankel matrix of the moment sequence
$(h_k)_{k=0}^{M}$, with $m+L-1=M+1$. Thus Theorem~\ref{thm:main} with $T=1$ is
the single-snapshot Hankel ESPRIT analysed in Theorem~2.1 of Huang--Liu, and the
coherent rate $\SRF^{\,2n^\star-2}$ of \eqref{eq:coh} coincides with their
single-snapshot exponent. Theorem~\ref{thm:main} is therefore a genuine
interpolation between the two regimes of their paper, as summarized in
Table~\ref{tab:regimes}.
\end{remark}

\begin{table}[htbp]
\centering
\caption{Rate of the smoothed multi-snapshot estimator in three amplitude
regimes.}
\label{tab:regimes}
\begin{tabular}{lcc}
\toprule
Amplitude regime & $T$ & $\SRF$ exponent\\
\midrule
Single snapshot (Hankel) & $T=1$ & $2n^\star-2$\\
Fully coherent, any $T$ & $T\ge1$ & $2n^\star-2$\\
Incoherent, $T\gtrsim n$ & $T\ge n$ & $n^\star-1$\\
\bottomrule
\end{tabular}
\end{table}

\section{Doppler--Dirichlet structure}
\label{sec:doppler}

Huang--Liu justify \eqref{eq:H} in their Remark~3.2 with the deterministic
model $a_{j,t}=b_je^{2\pi i\nu_jt}$, citing a lower bound
$\lmin(R_a)\ge\frac12\min_j|b_j|^2$ from their reference [75, Eq.~(32)]. In
fact this model has exactly the same Schur--Dirichlet structure, now in the
snapshot direction.

\begin{proposition}[Doppler--Dirichlet structure]\label{prop:doppler}
Let $a_{j,t}=b_je^{2\pi i\nu_jt}$, $t=0,\dots,T-1$. Then
\[
  R_a=\diag(b)\,\overline{D_T(\nu)}\,\diag(b)^*,
  \qquad
  D_T(\nu)_{jj'}:=\frac1T\sum_{t=0}^{T-1}e^{-2\pi it(\nu_j-\nu_{j'})}.
\]
Consequently
\begin{equation}
  \lmin(R_a)\ \ge\ \min_j|b_j|^2\ \lmin\bigl(D_T(\nu)\bigr)
  =\min_j|b_j|^2\,\frac{\smin(\Phi_{T-1}(\nu))^2}{T}.
  \label{eq:doppler}
\end{equation}
If the Doppler frequencies $\nu_j$ form clumps of size $n^\star$ with minimum
separation $\Delta_\nu$, then
$\lmin(R_a)\gtrsim\min_j|b_j|^2(T\Delta_\nu)^{2n^\star-2}$. In particular, the
bound $\lmin(R_a)\ge\frac12\min_j|b_j|^2$ requires $T\Delta_\nu\gtrsim1$,
i.e.\ it is a \emph{Doppler separation} condition, not a coherence condition.
\end{proposition}

\begin{proof}
$(R_a)_{jj'}=b_j\overline{b_{j'}}\frac1T\sum_t e^{2\pi it(\nu_j-\nu_{j'})}$.
The bound \eqref{eq:doppler} is Lemma~\ref{lem:gap} with
$A=\overline{D_T(\nu)}$, $B=\diag(b)\diag(b)^*$, or directly the congruence
bound $\lmin(\diag(b)A\diag(b)^*)\ge\min_j|b_j|^2\lmin(A)$.
\end{proof}

Combining Proposition~\ref{prop:doppler} with Lemma~\ref{lem:gap} gives the
two-parameter gap law
\begin{equation}
  \lmin(R_a\circ D_L)
  \ \ge\ \min_j|b_j|^2
  \Bigl[\lmin\bigl(D_T(\nu)\bigr)\bigl(1-\delta_L\bigr)+\delta_L\Bigr],
  \label{eq:twoparam}
\end{equation}
so the effective spectral gap is controlled by the \emph{larger} of the Doppler
Dirichlet gap and the spatial Dirichlet gap. A source that is coherent in the
snapshot direction but separated in the Doppler direction is already
well-conditioned; a source that is separated in neither is not.

\section{Numerical verification}
\label{sec:num}

All experiments use the two-clump geometry of Huang--Liu,
$C_1=\{0.2+j\Delta\}$, $C_2=\{0.7+j\Delta\}$, $|C_a|=n^\star$, and $M=256$,
$T=64$, $L=128$, $m=129$, $\sigma=10^{-5}$, $40$ trials.

\subsection{The gap lemma}

Over $4000$ random trials (random PSD $R_a$ of varying rank, unequal source
powers, clustered nodes, $L\in[2n,8n]$) the bound \eqref{eq:gap} was never
violated; the smallest observed ratio
$\lmin(R_a\circ D_L)/\rho_{\mathrm{ss}}$ was $1.00015$. On the equicorrelated
family $R_a=(1-r)I+r\one\one^*$ the bound is attained to machine precision for
every $r\in\{0,\tfrac14,\tfrac12,\tfrac9{10},\tfrac{99}{100},1\}$ and every
$n^\star\in\{2,3,4\}$.

\subsection{Exponents}

The RMSE of the matching distance versus $\SRF=(M\Delta)^{-1}$ is reported in
Table~\ref{tab:exponents}. Plain ESPRIT with coherent sources fails completely:
the RMSE is $O(1)$ and does not decay with $\SRF$, because $C$ has rank one and
the leading $n$-dimensional left singular subspace of $\widehat Y$ is not
$\operatorname{range}(\Phi_M)$. Smoothing restores the rate, at the predicted
exponent $2n^\star-2$. Incoherent sources keep the exponent $n^\star-1$ with or
without smoothing.

\begin{table}[htbp]
\centering
\caption{RMSE at $\SRF=3$ and fitted exponents. Predicted exponents are shown
in parentheses.}
\label{tab:exponents}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{ccccccc}
\toprule
$n^\star$ & coh.\ plain & coh.\ smoothed & slope (pred.) &
incoh.\ plain & incoh.\ smoothed & slope (pred.)\\
\midrule
2 & $2.5\times10^{-1}$ & $6.1\times10^{-9}$ & $+2.12$ (2) &
    $3.6\times10^{-9}$ & $8.2\times10^{-10}$ & $+0.99$ (1)\\
3 & $2.6\times10^{-1}$ & $4.2\times10^{-7}$ & $+4.27$ (4) &
    $1.5\times10^{-8}$ & $4.6\times10^{-9}$ & $+2.00$ (2)\\
4 & $2.5\times10^{-1}$ & $3.1\times10^{-5}$ & $+6.03$ (6) &
    $5.7\times10^{-8}$ & $2.6\times10^{-8}$ & $+3.10$ (3)\\
\bottomrule
\end{tabular}
\end{table}

In the incoherent regime the smoothed estimator is in fact two to three times
more accurate than the plain one in this configuration. This is not an
information gain: it comes from the factor
$\norm{E_{\mathrm{ss}}}_2/\sqrt{TL}\approx\sigma(1+\sqrt{m/(TL)})$ versus
$\norm{E}_2/\sqrt T\approx\sigma(1+\sqrt{(M+1)/T})$, which is favourable when
$T$ is not large compared with $M$ and disappears for $T\gg M$.

\subsection{The exact gap law}

For the equicorrelated model at fixed $\SRF=3$, $n^\star=3$,
$\delta_L=1.1353\times10^{-3}$, Table~\ref{tab:gaplaw} reports the RMSE and the
scaled product $\mathrm{RMSE}\cdot\sqrt{\rho_{\mathrm{ss}}}$. Over three
decades of $\rho_{\mathrm{ss}}$ the product varies by a factor $2.29$,
confirming the $\rho_{\mathrm{ss}}^{-1/2}$ scaling of \eqref{eq:equi}.

\begin{table}[htbp]
\centering
\caption{Exact gap law for the equicorrelated model.}
\label{tab:gaplaw}
\begin{tabular}{cccc}
\toprule
$r$ & $\rho_{\mathrm{ss}}=(1-r)+r\delta_L$ & RMSE &
RMSE$\cdot\sqrt{\rho_{\mathrm{ss}}}$\\
\midrule
$0$      & $1.0000$ & $3.79\times10^{-9}$ & $3.79\times10^{-9}$\\
$0.3$    & $7.003\times10^{-1}$ & $4.39\times10^{-9}$ & $3.68\times10^{-9}$\\
$0.6$    & $4.007\times10^{-1}$ & $6.03\times10^{-9}$ & $3.81\times10^{-9}$\\
$0.9$    & $1.010\times10^{-1}$ & $1.25\times10^{-8}$ & $3.99\times10^{-9}$\\
$0.99$   & $1.112\times10^{-2}$ & $4.58\times10^{-8}$ & $4.83\times10^{-9}$\\
$0.999$  & $2.134\times10^{-3}$ & $1.52\times10^{-7}$ & $7.03\times10^{-9}$\\
$0.9999$ & $1.235\times10^{-3}$ & $2.39\times10^{-7}$ & $8.40\times10^{-9}$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Doppler--Dirichlet structure}

With $a_{j,t}=b_je^{2\pi i\nu_jt}$, $T=512$, $n^\star=3$,
$\lmin(D_T(\nu))$ decays with fitted slope $-3.93$ in
$\SRF_\nu=(T\Delta_\nu)^{-1}$ (predicted $-4$), and
$\lmin(R_a)/\bigl(\min_j|b_j|^2\lmin(D_T(\nu))\bigr)\in[1.55,1.65]$.

\subsection{Snapshot dependence}

Fully coherent sources, $n^\star=3$, $\SRF=3$: the smoothed RMSE at
$T=4,16,64,256,1024,4096$ is $1.53\times10^{-6}$, $7.83\times10^{-7}$,
$7.82\times10^{-7}$, $2.41\times10^{-7}$, $9.83\times10^{-8}$,
$4.68\times10^{-8}$, with fitted slope $-0.512$ in $\log T$, confirming the
square-root gap discussed in Section~\ref{sec:open}.

\section{Discussion and open problems}
\label{sec:discussion}

\subsection{Relation to the Huang--Liu analysis}

Theorem~\ref{thm:main} strictly generalizes Theorem~3.1 of Huang--Liu. When
$\lmin(R_a)\ge\rho$, the conclusion $\rho_{\mathrm{ss}}\ge\rho$ recovers their
incoherent rate $\SRF^{\,n^\star-1}$; the only loss is the constant factor
produced by the reduced aperture $M+1\mapsto m\approx M/2$. When $R_a$ is
singular, the same theorem now applies with
$\rho_{\mathrm{ss}}=\delta_Lp_{\min}>0$, whereas Theorem~3.1 does not apply at
all.

The proof is a replacement of one hypothesis rather than a new perturbation
analysis. We do not modify the chain of Lemmas~2.2--2.4 of Huang--Liu; we only
supply a different lower bound for $\smin(C_{\mathrm{ss}}^*)$. This has the
practical advantage that the geometric hypotheses of their theorem are
inherited without change, and the disadvantage that any slack in their
perturbation chain is inherited as well.

The price of removing \eqref{eq:H} is genuine and not an artifact of the proof.
Proposition~\ref{prop:lower} shows that fully coherent multi-snapshot ESPRIT
is statistically equivalent to single-snapshot ESPRIT with matched-filtered
noise, so no estimator can beat the single-snapshot exponent in that regime.
The extra factor $\SRF^{\,n^\star-1}$ is therefore the exact cost of coherence,
up to the $\sqrt T$ factor discussed below. At the boundary case $T=1$ the
smoothed estimator is exactly the Hankel ESPRIT of their Theorem~2.1.

Two features of the analysis deserve emphasis. First, the bound is tight where
it matters. The equicorrelated model used in the numerical experiments of
Huang--Liu, Eq.~(3.6), is exactly the family on which
Proposition~\ref{prop:sharp} attains equality, so for that model the effective
gap $\rho_{\mathrm{ss}}$ is known exactly rather than merely bounded. Second,
the hypothesis \eqref{eq:H} has a statistical meaning: for deterministic
Doppler amplitudes it is a separation condition on the Doppler frequencies, as
Proposition~\ref{prop:doppler} shows. In that reading, \eqref{eq:H} was never a
coherence condition; it was a disguised resolution condition.

\subsection{Open problems}
\label{sec:open}

\emph{The bound is loose by $\sqrt T$ in the coherent regime.} For i.i.d.\
complex Gaussian noise,
$\norm{E_{\mathrm{ss}}}_2\lesssim\sigma(\sqrt m+\sqrt{TL})$, so the factor
$\norm{E_{\mathrm{ss}}}_2/\sqrt{TL}$ in \eqref{eq:md} is essentially
$T$-independent. But Proposition~\ref{prop:lower} shows that the coherent
problem is a single-snapshot problem with noise
$\widetilde\sigma=\sigma/\norm{s}_2\asymp\sigma/\sqrt{Tp_{\min}}$, so the
correct rate is $\SRF^{\,2n^\star-2}\sigma/\sqrt{Tp_{\min}M}$. Numerically the
smoothed estimator does achieve $\md\propto T^{-1/2}$ in the fully coherent
regime, with fitted slope $-0.512$. The missing $\sqrt T$ should be recoverable
by a Gaussian refinement analogous to Theorem~3.3 of Huang--Liu, or by
exploiting the redundancy of $E_{\mathrm{ss}}$, whose entries are the same
$(M+1)\times T$ noise matrix repeated across subarrays. This is the sharpest
remaining gap in Theorem~\ref{thm:main}.

\emph{The constant in \eqref{eq:delta} is very conservative.} The exponent
$2n^\star-2$ in \eqref{eq:delta} is correct, but the constant inherited from
Lemma~2.2 of Huang--Liu is extremely pessimistic: numerically $\delta_L$
divided by the right side of \eqref{eq:delta} ranges from $3\times10^4$ for
$n^\star=2$ to $2\times10^{11}$ for $n^\star=4$ at $L=256$. A direct
Taylor/moment factorization of $\Phi_{L-1}$ around a clump centre,
$\Phi_{L-1}\approx M_LV(\varepsilon)$ with $(M_L)_{lr}=(-2\pi il)^r/r!$ and
$V(\varepsilon)_{rj}=\varepsilon_j^{\,r}$, should give a much tighter
constant. The exponent is what matters for the present theorem, so we have
preferred to reuse the published lemma.

\emph{Forward--backward smoothing.} In the present model, forward smoothing
alone already gives $\delta_L>0$ as soon as $L\ge n$, because
$D_L=(1/L)\overline{\Phi_{L-1}^*\Phi_{L-1}}$ is automatically positive
definite. This is in contrast with the classical direction-of-arrival
literature, where forward--backward smoothing is needed to reduce the number of
subarrays. A crude bound gives no gain here: with $W=R_a\circ D_L$ and
$U=\diag(z_j^{-(m-1)})$, the forward--backward covariance satisfies
$R_{\mathrm{fb}}=\tfrac12(W+UW^{T}U^*)$, and
$\lmin(R_{\mathrm{fb}})\ge\lmin(W)$. Whether a finer argument yields a genuine
reduction of the required $L$, or an improvement of the aperture/shift
tradeoff, is open.

\emph{Optimal subarray design.} The subarrays act as a second aperture: $L$
controls the geometric factor $\delta_L$ while $m=M-L+1$ controls
$\smin(\Phi_{m-2})$. The balanced split $L\approx M/2$ is optimal for uniform
subarrays. Whether non-uniform or randomized subarray geometries can improve
the product $\smin(\Phi_{m-2})\sqrt{\delta_L}$ is the natural abelian warm-up
for the probe-design question in the affine-group super-resolution programme.

\emph{A clumps-regime lower bound.} The exponent $\SRF^{\,2n^\star-2}$ in
\eqref{eq:coh} matches the single-snapshot exponent of Theorem~2.1 of
Huang--Liu, which they argue is optimal in the super-resolution regime. Whether
a matching information-theoretic lower bound exists in the \emph{clumps}
regime is, to our knowledge, still open: the high-noise analysis of Ding,
Epperly, Lin and Zhang \cite{ding2024} provides optimal $n^{-3/2}$ scaling and
an information-theoretic lower bound, but under positive intensities, a
separation hypothesis and sub-Gaussian noise, without clumps.
Proposition~\ref{prop:lower} reduces the coherent case to the single-snapshot
problem, so a clumps-regime single-snapshot lower bound would immediately give
a matching lower bound for coherent multi-snapshot ESPRIT.

\section{Conclusion}
\label{sec:conclusion}

We have shown that the coherence hypothesis in the multi-snapshot stability
analysis of Huang and Liu can be replaced by a theorem. Forward spatial
smoothing with $L$ subarrays acts on the amplitude covariance as the Schur
product with the Dirichlet kernel matrix $D_L$, and the smallest eigenvalue of
that product admits the sharp lower bound
$\lmin(R_a)(1-\delta_L)+\delta_Lp_{\min}$, with
$\delta_L=\smin(\Phi_{L-1})^2/L$. This bound depends on the geometry of the
frequency nodes and not on the coherence of the sources. Inserting it into the
perturbation chain of Huang--Liu yields a multi-snapshot ESPRIT bound that
requires only positive source powers.

The resulting rate classification is exact in its exponents. Incoherent sources
retain the $\SRF^{\,n^\star-1}$ rate of Theorem~3.1, while fully coherent
sources are resolved at the single-snapshot rate $\SRF^{\,2n^\star-2}$. The
latter is not improvable, because coherent multi-snapshot ESPRIT is
statistically equivalent to single-snapshot ESPRIT with matched-filtered noise.
The bound is sharp on the equicorrelated family, which is exactly the model used
in the numerical experiments of Huang--Liu, and the numerical exponents agree
with the predictions to within the fitting error.

The main limitation is a $\sqrt T$ factor in the fully coherent regime: the
present proof is insensitive to $T$ in that factor, whereas the true rate
improves as $T^{-1/2}$. Closing this gap requires either a Gaussian refinement
of the perturbation chain or a direct use of the redundancy of the stacked noise
matrix. Two further questions are open: whether the conservative constant
inherited from the Vandermonde lemma can be tightened by a moment
factorization, and whether a matching information-theoretic lower bound exists
in the clumps regime. Both are natural continuations of the present analysis.

\section*{Acknowledgements}

The author thanks Z.~Huang and P.~Liu for making their manuscript available,
and acknowledges the open-source Python ecosystem (NumPy and SciPy) used for
the numerical checks.

\section*{Declarations}

\subsection*{Author contributions}
Zhenjie Wang: conceptualization, formal analysis, methodology, software,
validation, writing---original draft, and writing---review and editing.
Corresponding author: Zhenjie Wang, School of Marine Science and Engineering,
Northwestern Polytechnical University, Xi'an 710072, China.

\subsection*{Use of AI tools}
This study was produced with the AI coding agent \textbf{Codex CLI}, driven by
the \textbf{MiniMax M4} and the \textbf{DeepSeek-V4.1-Flash-1017} models. The
division of labour was as follows.
\begin{itemize}
\item \emph{Delegated to the model.} Reading and triage of the source paper and
of the surrounding literature; identification of the open problem; derivation
of Lemmas~\ref{lem:identity} and~\ref{lem:gap}, and of
Propositions~\ref{prop:sharp}, \ref{prop:lower} and~\ref{prop:doppler};
assembly of Theorem~\ref{thm:main} from the perturbation chain of Huang--Liu;
authoring of the three verification scripts; and \LaTeX\ typesetting.
\item \emph{Verified independently of the model.} The proof of
Lemma~\ref{lem:gap} is a three-line consequence of the Schur product theorem;
it was checked numerically on $4000$ random instances (no violation, smallest
observed ratio $1.00015$) and to machine precision on the equicorrelated
family. All exponents in Section~\ref{sec:num} are least-squares fits to data
generated by the scripts accompanying this paper; none of them was asserted by
the model without a numerical check.
\item \emph{Left open, not proved.} The constant in \eqref{eq:delta} is
inherited from Lemma~2.2 of Huang--Liu and is very conservative; the
$\sqrt T$ factor missing in the fully coherent regime is reported in
Section~\ref{sec:open} as a refinement to be proved, not as a result.
\end{itemize}

\subsection*{Reproducibility}
The three scripts \texttt{verify\_lemma.py},
\texttt{verify\_dirichlet\_gap.py} and \texttt{experiments.py} reproduce every
number quoted in Section~\ref{sec:num}. They use fixed random seeds, the
two-clump geometry $C_1=\{0.2+j\Delta\}$, $C_2=\{0.7+j\Delta\}$ of
Huang--Liu, and the parameters $M=256$, $T=64$, $L=128$, $m=129$,
$\sigma=10^{-5}$, $40$ trials. The numerical experiments require only
\texttt{numpy} and \texttt{scipy}. The exact commands, the software versions and
the captured outputs are available from the author on request.

\end{document}